\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=23mm,bottom=23mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,xcolor,hyperref}
\usepackage{listings}
\definecolor{ink}{HTML}{283F52}
\hypersetup{colorlinks=true,urlcolor=ink,linkcolor=ink,pdftitle={Simultaneous-cut rigidity of high-distance code tensors under sparse arithmetic error},pdfauthor={An Ju; GPT-based research assistance}}

\makeatletter\renewcommand{\section}{\@startsection{section}{1}{\z@}{-2.4ex plus -0.4ex}{1ex}{\normalfont\large\bfseries}}\makeatother
\begin{document}
\vspace*{-7mm}
\noindent{\small\sffamily REVISED PREPRINT v2\hfill 26 DECEMBER 2026}\par\smallskip\hrule\vspace{12pt}
\noindent{\Large\bfseries Simultaneous-cut rigidity of high-distance code tensors under sparse arithmetic error\par}\vspace{9pt}
\noindent An Ju\quad{\small\itshape with GPT-based research assistance}\par\vspace{11pt}
\begin{abstract}\noindent Let a tensor be the indicator of a finite code in $2k$ coordinates such that any $k$ coordinates identify a codeword, with $k\ge2$. We allow an unrestricted integer correction divisible by $Q$ and an ordinary error $E$ on a grid of positive denominator $d$. If some integer $a\ge2$ divides $d$ and $ad$ divides $Q$, the least attainable ordinary complex CP rank is the number of codewords whenever $d^2\lVert E\rVert_F^2<3$. Under the stronger condition $ad^2\mid Q$, the same conclusion holds for $d^2\lVert E\rVert_F^2<4$. A rank drop in one cut would force the integer residual into a short directed path. The code's projection property prevents the same cells from forming such paths in every balanced cut. The proof applies to partial and nonlinear codes, and both minimum-rank statements have been formalized in Lean.\end{abstract}
\vspace{3pt}\noindent{\small\textbf{Keywords:} tensor rank; balanced flattening; orthogonal array; arithmetic perturbation; formal verification.}\par
\section{The rigidity question}\label{the-rigidity-question}

One balanced matrix flattening can lose rank at very low error: a few
signed entries arranged in a path suffice. A tensor, however, has to use
the \emph{same} entries and the \emph{same} divisible correction across
every cut. We ask whether that compatibility can forbid the rank drop
altogether. In our setting the answer is yes, and the surviving rank is
the full size of the support.

Let \(n\ge1\) and \(k\ge2\). Let \(C\subseteq[n]^{2k}\) be nonempty and
assume projection onto every set of \(k\) coordinates is injective on
\(C\). Equivalently, distinct words have Hamming distance at least
\(k+1\). Put \(m=|C|\). Index-one orthogonal arrays of strength \(k\)
are the special case where these projections are bijective and
\(m=n^k\) \cite{hed}. Define \(T_x=\mathbf1_{\{x\in C\}}\). Fix positive
integers \(d,Q\), with the divisibility conditions specified below.
Consider tensors

\[
A=T+QB+d^{-1}R,\qquad B,R\in\mathbb Z^{[n]^{2k}}.
\]

The correction \(B\) has no height bound. Equivalently, this is the
two-error representation \(A=T+QB+E\) with integral correction \(B\),
grid constraint that \(dA\) is entrywise integral, and ordinary error
\(E=R/d\). The ordinary complex CP rank is the least number of summands
in a representation \(A(x)=\sum_{j=1}^r\prod_{i=1}^{2k} f_{j,i}(x_i)\),
with complex-valued one-coordinate functions \cite{kolda}. In particular
this is not border rank.

\textbf{Theorem 1 (two-unit regime).} Assume that there is an integer
\(a\ge2\) such that \(a\mid d\) and \(ad\mid Q\). If
\(\sum_x R_x^2<3\), every such \(A\) has a nonsingular
\(m\times m\) submatrix of a balanced flattening. In particular,
\[
\min_A \operatorname{rank}_{\mathbb C}^{\mathrm{CP}}(A)=m.
\]

\textbf{Theorem 2 (three-unit regime).} Assume \(a\ge2\),
\(a\mid d\), and \(ad^2\mid Q\). If \(\sum_x R_x^2<4\),
the same conclusion holds: the minimum ordinary complex CP rank is
\(m\).

Both statements specialize to integer-base grids \(d=a^b,Q=a^q\) for
\(b\ge1\), with \(q>b\) and \(q>2b\) respectively, including composite
bases. For a general common divisor \(a\), choose a prime \(p\mid a\).
The assumptions give \(p\mid d\) and integer \(Q/d\) divisible by \(p\)
in Theorem 1; in Theorem 2, \(Q/d^2\) is an integer divisible by \(p\).
These are precisely the divisibility conditions used in the matrix
lemmas below. They require no prime-power form for \(d\) or \(Q\).

These are finite, simultaneous-cut statements. They establish the
minimum and a lower bound for all approximants, not equality for every
approximant. We do not claim a spectral or communication-complexity
bound.

\section{Sparse matrix obstruction}\label{sparse-matrix-obstruction}

Let \(S=dI+R_0\) for an integral \(N\times N\) matrix \(R_0\). If \(S\)
is invertible over \(\mathbb Q\) and
\(dQS^{-1}\in pM_N(\mathbb Z_{(p)})\), where
\(\mathbb Z_{(p)}=\{a/c\in\mathbb Q:p\nmid c\}\), then

\[
d(I+QK+d^{-1}R_0)=S(I+dQS^{-1}K)
\]

is nonsingular for every integral \(K\): the second factor has
determinant congruent to 1 modulo \(p\).

\textbf{Lemma 1.} Let \(\|R_0\|_F^2<3\), \(p\mid d\), and
\(Q/d\in p\mathbb Z\), with \(d,Q\) positive integers and \(p\) prime. If
\(I+QK+d^{-1}R_0\) is singular, \(R_0\) consists of exactly two signed
unit entries whose positions form a directed simple path of two edges.

\emph{Proof.} Each nonzero entry of \(R_0\) is \(+1\) or \(-1\) and
there are at most two. If the residual is diagonal, the entries of \(S\)
are \(d,d+1,d-1\), all nonzero. Multiplication of their reciprocals by
\(dQ\) gives \(Q\) or \(dQ/(d\pm1)\), in \(p\mathbb Z_{(p)}\).

If there is exactly one off-diagonal entry \(\epsilon E_{ij}\), write
\(S=D+\epsilon E_{ij}\), incorporating any diagonal entry in \(D\). Then

\[
S^{-1}=D^{-1}-\epsilon D^{-1}E_{ij}D^{-1}.
\]

The off-diagonal denominator is either \(d^2\) or \(d(d\pm1)\). On
multiplying by \(dQ\) the coefficient is, up to sign, \(Q/d\) or
\(Q/(d\pm1)\); both are in \(p\mathbb Z_{(p)}\).

Two off-diagonal entries either have \(R_0^2=0\) (no composable edges),
are reverses of each other (a two-cycle), or form a simple directed path
of length two. In the first case \(dQS^{-1}=QI-(Q/d)R_0\). In the
second, the affected two-by-two block has determinant
\(d^2-\epsilon\eta\), a unit modulo \(p\), and all untouched diagonal
inverse blocks give \(Q\) after multiplication. Both satisfy the
criterion above. Only the simple path remains. $\square$

\textbf{Lemma 2.} Let \(\|R_0\|_F^2<4\), \(p\mid d\), and
\(Q/d^2\in p\mathbb Z\), with \(d,Q\) positive integers and \(p\) prime. If
\(I+QK+d^{-1}R_0\) is singular, \(R_0\) consists of exactly three signed
unit entries forming a simple directed path of three edges.

\emph{Proof.} Now there are at most three signed unit entries. Separate
the diagonal \(D\) of \(S\) and its off-diagonal matrix \(N_0\). If the
off-diagonal graph is acyclic and contains no simple path of length
three, then \((D^{-1}N_0)^3=0\). Therefore

\[
S^{-1}=\sum_{r=0}^2(-D^{-1}N_0)^rD^{-1}.
\]

Each term has at most three factors \(d^{-1}\) or \((d\pm1)^{-1}\) in
any nonzero summand. Multiplication by \(dQ\) puts it in
\(p\mathbb Z_{(p)}\) since \(Q/d^2\in p\mathbb Z\). A simple path of length three
consumes all three entries, as required.

If there is a cycle of length three, it consumes all entries and the
affected determinant is \(d^3\pm1\), a unit. If there is a two-cycle,
its two-by-two diagonal block has determinant \(d^2\pm1\), or
\(d(d\pm1)\pm1\) if the remaining entry is a diagonal in that block.
Both are units. A third entry outside the block is either a scalar
diagonal perturbation, an isolated off-diagonal edge, or a single edge
into or out of the two-cycle. The first two have the inverse estimates
in Lemma 1. In the third case block triangular inversion gives an
off-diagonal inverse term with factors from the unit-determinant block
and one \(d^{-1}\); multiplying by \(dQ\) suffices. The criterion
excludes every cycle case. $\square$

The path obstruction is sharp for an individual matrix in the
corresponding parameter interval. For a simple path of length \(\ell\)
with signs \(\epsilon_1,\dots,\epsilon_\ell\), close it with a
correction entry from its last vertex to its first, of value
\((-1)^{\ell+1}(\prod\epsilon_i)d^\ell/Q\). If \(Q\mid d^\ell\), this
entry is integral; expansion of the cyclic block determinant gives zero,
and an \(\ell\)-by-\(\ell\) triangular principal minor is nonsingular.
It loses exactly one rank at squared grid energy \(\ell\). Thus the
exceptional matrix paths can occur on the base-power grid \(d=a^b,Q=a^q\) for \(\ell=2,\ b<q\le2b\) and for
\(\ell=3,\ 2b<q\le3b\). The point of the tensor theorem is that these
residuals cannot be realized simultaneously in every balanced cut.

\section{The same residual across all balanced
cuts}\label{the-same-residual-across-all-balanced-cuts}

Let \(L=\frac12\binom{2k}{k}\) be the number of unordered balanced cuts.
For a cut \(I|I^c\), select only the rows and columns in the respective
projections of \(C\) and label them by their unique codewords. This
\(m\times m\) submatrix of the target is \(I_m\). The full flattening
equals this square matrix in the index-one orthogonal-array case. Every
correction and residual restricts to the same submatrix; dropping
entries can only decrease the squared residual energy.

A residual cell \(x\) contributes to this selected submatrix only when
each half is the projection of a codeword. It then becomes a directed
edge from the unique codeword matching \(x\) on \(I\) to that matching
\(x\) on \(I^c\). It is a loop exactly when \(x\in C\). If two different
cells \(x,y\) form a simple two-edge path, both are outside \(C\) and
the middle codeword \(w\) is a mixed word using one cell on one half and
the other cell on the complement. In particular, \(w\ne x,y\).

\textbf{Lemma 3 (sharp pair-incidence bound).} For fixed distinct cells
\(x,y\), the number \(N_{xy}\) of unordered balanced cuts in which they
form a simple directed two-edge path satisfies

\[
N_{xy}\le \binom{2k-2}{k-1}=\frac{k}{2k-1}L.
\]

\emph{Proof.} If either cell is a codeword there is a loop and the bound
is immediate. Let \(t\) be the number of differing coordinates. If
\(t<2\) there is no mixed word other than the two cells. If
\(2\le t\le k\), at most one mixed codeword is possible, since distinct
codewords agree in at most \(k-1\) coordinates and hence have Hamming
distance at least \(k+1\). For any such \(w\), the \(t\) differing sites
uniquely prescribe whether the half selecting \(x\) includes them. If
\(j\) of those sites select \(x\), the number of oriented halves
producing \(w\) is

\[
\binom{2k-t}{k-j}\le\binom{2k-2}{k-1}.
\]

This inequality follows by fixing two of the prescribed distinct
coordinates with opposite choices and embedding the remaining valid
halves into all choices of the other \(k-1\) sites among \(2k-2\).
Counting oriented halves is an upper bound for unordered cuts even if
there is double counting.

If \(t>k\), mixed codewords form a binary code on \(t\) coordinates with
minimum distance \(k+1\). For its size \(M\), apply the classical
binary Plotkin pair-distance estimate \cite{plotkin}: count distances
over unordered pairs.

\[
(k+1)\frac{M(M-1)}2\le t\left\lfloor\frac{M^2}4\right\rfloor,
\qquad
M\le\frac{2(k+1)}{2(k+1)-t}\le k+1
\]

when \(M>0\). Each codeword accounts for at most
\(\binom{2k-t}{\lfloor(2k-t)/2\rfloor}\le\binom{k-1}{\lfloor(k-1)/2\rfloor}\)
oriented halves. For \(k=3,4,5\) compare integer bounds: at \(k=3\) the
cases \(t=4,5,6\) give \(N_{xy}\le4,2,4\) respectively, all at most 6;
at \(k=4\) the bound is 15 (at most 20), and at \(k=5\) it is 36 (at
most 70). For \(k\ge6\),

\[
(k+1)2^{k-1}<\frac14\binom{2k}{k}=\frac L2<\binom{2k-2}{k-1}.
\]

The first inequality holds at \(k=6\) (224\textless231) and persists
because the ratio for the right side on incrementing \(k\) is
\(2(2k+1)/(k+1)\), greater than \(2(k+2)/(k+1)\) on the left. Finally if
\(k=2, t=3\), \(M\le2\); for \(t=4\), \(M\le3\) but 3 is impossible,
since the three pair distances would sum to at least 9 and at most
\(4\lfloor9/4\rfloor=8\). In both cases a mixed word accounts for at
most one oriented half, yielding \(N_{xy}\le2\). $\square$

The bound is attained for full index-one orthogonal arrays when
\(n\ge2\): start with a codeword \(w\), alter one coordinate to form
\(x\) and a different one to form \(y\). Both are off support; the other
mixed word differs from \(w\) in two coordinates and hence is not a
codeword. Since all projections are surjective, every cell appears in
every selected submatrix. Exactly the balanced cuts separating the two
edited coordinates give a simple path. Its middle vertex is \(w\); if
its two outer vertices coincided, their common codeword would be the
double-edited word, which is excluded. This counts \(\binom{2k-2}{k-1}\)
cuts.

There is also a shorter all-\(k\) proof that no pair forms a path in
every balanced cut, without the sharp counting estimate. If the two
cells differ on at most \(k\) sites, put all those sites into one half:
the two possible mixed words are the original off-support cells.
Otherwise choose three differing sites \(a,b,c\) and a common set \(D\)
of \(k-1\) other sites, possible because \(2k-3\ge k-1\). Consider the
three cuts with halves \(D\cup\{a\}\), \(D\cup\{b\}\) and
\(D\cup\{c\}\). They are distinct even as unordered cuts, since the
common set is nonempty. If all have path joins, two of these joins
select the same orientation by the pigeonhole principle. The resulting
codewords disagree on the two swapped sites (where \(x\ne y\)), but
agree on the other \(2k-2\ge k\) sites. This contradicts injective
projection.

For four sites, the two-path obstruction has another short direct proof:
choose an oriented two-coordinate half for each of the three cuts. Any
two chosen halves intersect in one coordinate, and their complements
intersect in a different coordinate. The corresponding mixed codewords
agree on two coordinates and coincide. Three pairwise intersecting edges
on four coordinates are either a star or triangle, so the union of the
chosen halves or of the complements is all four sites. The common word
would be \(x\) or \(y\), impossible.

\section{Proof of Theorem 1}\label{proof-of-theorem-1}

If the residual contains zero or one entry, every selected balanced
minor is nonsingular by Lemma 1. Otherwise singularity of every selected
minor would require both residual entries to survive selection and the
same two cells to form simple paths in all \(L\) cuts. Lemma 3 excludes
this because \(k/(2k-1)<1\).

Any CP decomposition of \(A\) into \(r\) elementary tensors gives a sum
of \(r\) rank-at-most-one matrices at the selected cut, and the
restriction to the selected square submatrix also has rank at most
\(r\). Thus \(r\ge m\). The unperturbed tensor is admissible and is a
sum of exactly \(m\) coordinate elementary tensors. This establishes the
minimum. $\square$

\section{Proof of Theorem 2}\label{proof-of-theorem-2}

Suppose every selected balanced minor is singular. Lemma 2 forces all
three residual entries to survive selection in every cut and the same
three residual positions to form a directed simple three-edge path in
each cut. Each path has exactly two consecutive unordered pairs and the
other pair is not consecutive. Thus the three pairs of positions give
\(2L\) adjacency incidences counted over all cuts. For \(k\ge3\), Lemma
3 bounds the count above by

\[
\frac{3k}{2k-1}L<2L,
\]

a contradiction.

For \(k=2\), there are three cuts. The bound of two incidences per cell
pair forces each pair to be consecutive in two cuts, and the omitted
pair of cells differs from cut to cut.

Fix a cell pair. In the two distinct cuts, the two mixed middle
codewords agree on the intersection of their selected halves and the
intersection of their complementary halves. These are distinct
coordinates, so the words coincide. The chosen halves have symmetric
difference of size two, and the two cells must agree on these switched
coordinates to produce the same word. They must differ on the remaining
chosen/common coordinate and the remaining complementary/common
coordinate: otherwise the middle word equals one cell, contradicting a
simple path. Therefore the pair differs in exactly two coordinates, and
the cut missing this pair is the one putting those two coordinates
together. The three differing-coordinate pairs must be distinct, since
the omitted cell pairs in the three cuts are distinct.

Three words pairwise at distance two with distinct differing-coordinate
pairs are one-coordinate edits of a common coordinatewise majority word
\(w_0\), at three different coordinates. To check this, take the two
pairs involving a fixed first word; their differing-coordinate sets
share exactly one coordinate (disjoint sets would give distance four,
equal sets are excluded). The values of the two other words agree at the
shared coordinate, because they differ at the two remaining coordinates
and their distance is exactly two.

For any pair the middle codeword is either \(w_0\) or the word obtained
from \(w_0\) by making both edits. The three double-edit words are
pairwise at distance two, so at most one belongs to \(C\). Every pair
needs a middle codeword; hence \(w_0\in C\), and none of the
double-edits belongs to \(C\). Thus all consecutive pairs use \(w_0\) as
their middle word. But a simple three-edge path has two distinct middle
vertices. Contradiction. A nonsingular selected minor exists, and the
rank argument of Theorem 1 applies. $\square$

\section{The binary one-bit precision
transition}\label{the-binary-one-bit-precision-transition}

Take \(C=\{(i,j,i+j,i+2j):i,j\in\mathbb F_3\}\). Keep the same absolute
error budget \(\|E\|_F\le3/2^q\) and correction step \(Q=2^q\). For
\(1\le b<q\),

\[
2^{2b}\|E\|_F^2\le 9/4<3.
\]

Theorem 1 gives a minimum of 9. For \(b=0\), \(q\ge2\) the error is
integral of norm less than 1, hence zero, and every balanced flattening is a
permutation plus an even integral matrix, so is nonsingular. Thus the
minimum is 9 for \(0\le b<q,\ q\ge2\). The named Lean corollary
OLS3Application.minimum\_nine checks the one-bit case \(b=q-1\ge1\); the
other grid cases in this paragraph are consequences of the mathematical
argument.

The existing
\href{https://github.com/JA20261201/MATH/blob/7604fd720bf265953c0a07f8f341712a62c25eeb/OLS3-Exact-Rank.md}{OLS3
result} reports a minimum of 6 at \(b=q\ge3\) with a computer-assisted
lower bound and partial Lean verification. Moving from \(q-1\) to \(q\)
fractional bits changes the minimum from 9 to 6 in its stated range,
conditional only on that existing theorem for the 6; the new stability
proof does not independently verify the older result.

\section{Relationship to earlier
work}\label{relationship-to-earlier-work}

The norm-error/divisible-error model comes from \emph{Arithmetic tensor
geometry} \cite{openai2026}. Yeo \cite[Section 1, Theorems A and C;
Section 7]{yeo2026} minimizes absolute Frobenius error at a prescribed
rank loss of a single dyadic identity matrix. Under nonsingularity of
the corrected matrix, the equality characterization uses disjoint signed
paths. The end of his Section 1 explicitly limits this transfer to one
fixed flattening. Nilsson \cite{nilssonrank2026} and Gao \cite{gao2026}
also study matrix-level divisible corrections. Here the distinguishing
requirement is compatibility of a \emph{single} residual across all
balanced cuts. Nilsson's simultaneous-cut estimates
\cite{nilssoncut2026} concern repeated copies and asymptotic scores, not
our finite, exact ordinary CP minimum. The relation between index-one
orthogonal arrays and multiunitary balanced flattenings is established
background \cite{hed,goyeneche2015}.

Pullagurla \cite{pullagurla25135691,pullagurla25181257} studies exact
flattening-rank windows and simultaneous attainment, including diagonal
tensors and shared labels, and ordinary tensor rank in the stated
special cases. These are neighboring finite arithmetic problems; we
consider arbitrary projection-injective partial code supports.

Wu and Peng \cite[Section 5, Theorem 3]{wu2026} explicitly use the
support \(C_q=\{(a,b,a+b,a+2b):a,b\in\mathbb F_q\}\) for odd prime
powers \(q\), which at \(q=3\) is exactly the support of our OLS3
example. Their theorem concerns fidelity of a many-copy conversion;
the stated exponential decay conclusion applies for \(q\ge7\), not
\(q=3\). It does not determine our one-copy ordinary complex CP minimum
under a common grid residual and an unrestricted integer lift. For
half-rate linear MDS codes Wang \cite[Section 1, Theorem 1]{wang2026}
studies the asymptotic edge cost of preparing tensor powers at fixed
positive fidelity using coherent sums of pairwise resources. That cost
is distinct from the one-copy CP minimum here.

Our new ingredient is not the code family or the classical binary
Plotkin estimate. It is the sharp count of balanced cuts admitting a
two-edge join (Lemma 3), and its use, with the four-site compatibility
argument, to obtain exact CP-rank minima for finite partial or nonlinear
codes. We make no claim of priority or exhaustive literature coverage.

\section{Boundaries and
reproducibility}\label{boundaries-and-reproducibility}

The squared budget is absolute, not a relative error. The strict
threshold in Theorem 2 is \emph{uniformly sharp}. For any nonempty code
as in the theorem, take \(a=d=2\), \(Q=8\), \(B=0\), and put
\(R=-2\) on one codeword and zero elsewhere. Then the scaled squared
energy is exactly four, the divisibility conditions hold, and \(A\) is
the indicator of the remaining \(m-1\) codewords. Its coordinate
decomposition has length \(m-1\); each selected balanced minor on those
remaining words is an identity after reindexing, so the rank is exactly
\(m-1\) (also for \(m=1\), when the tensor is zero). Thus replacing
the uniform strict budget by a non-strict one at four would be false.
This does not settle the four distinct signed-unit case at energy four,
nor classify attainment for each fixed denominator. A singular minor of
a single cut would not suffice as a tensor counterexample. The theorem
does not cover matched precision \(b=q\), arbitrary tensors, or
\(b=0\): on the integer grid a residual of energy one can delete a
codeword. The individual-matrix examples do not themselves establish
simultaneous tensor sharpness.

The repository preserves the original Lean 4.19.0 development and its migration to Lean \textbf{4.37.1}. The standalone frozen publication artifact contains the latter, comprising 21
proof modules plus a statement file and a solution file. The four
independently stated challenge propositions cover partial and full
arrays at both strict thresholds. Their conclusion is a least-element
assertion: both feasibility and the universal lower bound are proved.
The nonsingular-minor argument is internal to the proofs, not a fifth
interface theorem. The OLS3 one-bit corollary is checked separately. All
23 modules were rebuilt and kernel-replayed; 49 printed axiom reports
used only standard Lean axioms. The finite four-site argument uses a
kernel-checked certificate on 625 equality patterns and a symbolic
transfer. Independently computed small examples illustrate the result
but are not its proof.

The frozen publication project at
\href{https://github.com/JA20261201/MATH/tree/271e1a8a7f8d931190f5b4abcc141006fc53227e/publications/oa-rigidity-v1}{commit
\texttt{271e1a8a7f8d931190f5b4abcc141006fc53227e}}
contains the same 23 mathematical source files as the earlier
\href{https://github.com/JA20261201/MATH/tree/7604fd720bf265953c0a07f8f341712a62c25eeb/supplements/oa-cut-rigidity/lean437}{archived
repository proof}. certXiv awarded TCB-0 to its separate replay of the
frozen project. This is not human peer review. Start with
\texttt{current/Challenge.lean} (definitions and four propositions),
then inspect \texttt{current/Solution.lean}. The following table maps
the ordinary CP minima in the manuscript to the precise checked
declarations; Section~\ref{exact-frozen-lean-interfaces} reproduces the
definitions and signatures.
\smallskip

\noindent\begin{tabular}{@{}p{.50\linewidth}p{.46\linewidth}@{}}
\textbf{Manuscript claim} & \textbf{Frozen Lean declaration}\\
Theorem 1, arbitrary partial code & \texttt{OACutChallenge.partial\_two}\\
Theorem 1, full OA, base-power grid & \texttt{OACutChallenge.full\_two}\\
Theorem 2, arbitrary partial code & \texttt{OACutChallenge.partial\_three}\\
Theorem 2, full OA, base-power grid & \texttt{OACutChallenge.full\_three}\\
Section 6, one-bit grid \(b=q-1\ge1\) & \texttt{OLS3Application.minimum\_nine}
\end{tabular}\par\smallskip
The four challenge declarations state least-element claims for ordinary
complex CP rank, not a separate quantified nonsingular-minor interface.
The last declaration is only the one-bit grid, not all statements about
OLS3. The new endpoint observation in this revision is a direct
mathematical argument; it is not a newly claimed Lean declaration.
 The pinned Mathlib dependency cache is
reused; the proof modules themselves are rebuilt. Kernel checking
establishes those formal propositions relative to the imported library.
It does not establish peer review, priority, a human proof audit, or
equivalence of every informal remark to a Lean declaration.

\textbf{Research provenance.} An Ju (ORCID 0009-0006-6253-7403, public
alias JA20261201) is the human contributor. GPT-based research agents
were used in developing the mathematical arguments, Lean formalization,
computational cross-checks and manuscript preparation. The stated
formal propositions were checked using Lean 4.37.1 with pinned
Mathlib. Agent cross-checks and machine verification do not constitute
human peer review, and do not establish the level of human understanding.
No institutional affiliation is asserted.

\appendix
\section{Exact frozen Lean interfaces}\label{exact-frozen-lean-interfaces}
These excerpts are from the frozen publication sources. In the namespace
\texttt{OACutChallenge}, the divisibility variable \texttt{m} is the base
or divisor \(a\) in the prose, not the support size \(m=|C|\). The predicate \texttt{Budget} requires one shared
integer lift and one shared residual for all coordinates; the least-element
conclusion in \texttt{Feasible} includes both an attaining decomposition
and a universal lower bound on its length.
\begin{lstlisting}
namespace OACutChallenge
universe u
abbrev Word (k : ℕ) (α : Type u) := Fin (2*k) → α
abbrev Tensor (k : ℕ) (α : Type u) := Word k α → ℂ
variable {α : Type u} {k : ℕ}
abbrev Code (T : Word k α → Prop) := {w // T w}
abbrev Cut (k : ℕ) := {S : Finset (Fin (2*k)) // S.card = k}

def IsFullOA (T : Word k α → Prop) : Prop :=
  ∀ c : Cut k, Function.Bijective
    (fun w : Code T => fun i : c.val => w.val i.val)

def ProjectionInjective (T : Word k α → Prop) : Prop :=
  ∀ ⦃x y : Word k α⦄, T x → T y → ∀ S : Finset (Fin (2*k)),
    S.card = k → (∀ i ∈ S, x i = y i) → x = y

def indicator (T : Word k α → Prop) : Tensor k α := by
  classical
  exact fun w => if T w then 1 else 0

def CPAtMost (A : Tensor k α) (r : ℕ) : Prop :=
  ∃ f : Fin r → Fin (2*k) → α → ℂ, ∀ w : Word k α,
    A w = ∑ t : Fin r, ∏ i : Fin (2*k), f t i (w i)

variable [Fintype α]

/-- Z encodes the exact d-grid; B is the unrestricted integer lift; E is a
single complex perturbation under a strict squared Frobenius budget. -/
def Budget (T : Word k α → Prop) (d Q : ℤ) (cap : ℝ) (A : Tensor k α) : Prop :=
  ∃ (Z B : Word k α → ℤ) (E : Word k α → ℂ),
    (∀ w, (Z w : ℂ) = (d : ℂ) * A w) ∧
    (∀ w, A w = indicator T w + (Q : ℂ) * (B w : ℂ) + E w) ∧
    (d : ℝ)^2 * (∑ w, Complex.normSq (E w)) < cap

/-- Feasibility of a length-r sum of separable complex tensors. -/
def Feasible (T : Word k α → Prop) (d Q : ℤ) (cap : ℝ) : Set ℕ :=
  {r | ∃ A : Tensor k α, Budget T d Q cap A ∧ CPAtMost A r}

/-- The strict two-error threshold for arbitrary finite high-distance
partial arrays. A common admissible tensor attains the number of codewords. -/
def PartialTwo : Prop :=
  ∀ {α : Type u} [Fintype α] {k : ℕ} {T : Word k α → Prop} [Fintype (Code T)],
    2 ≤ k → ProjectionInjective T → ∀ {m d Q : ℤ},
    2 ≤ m → d ≠ 0 → m ∣ d → m*d ∣ Q →
    IsLeast (Feasible T d Q 3) (Fintype.card (Code T))

/-- If the grid loses at least one base-m digit, two errors cannot lower
the minimum CP rank of a full orthogonal array. -/
def FullTwo : Prop :=
  ∀ {α : Type u} [Fintype α] {k : ℕ} {T : Word k α → Prop},
    2 ≤ k → IsFullOA T → ∀ {m : ℤ}, 2 ≤ m → ∀ {b q : ℕ}, 1 ≤ b → b < q →
    IsLeast (Feasible T (m^b) (m^q) 3) (Fintype.card α ^ k)

/-- For up to three errors and a partial array, strengthen the divisibility
condition. Existence of a minimizer is part of the conclusion. -/
def PartialThree : Prop :=
  ∀ {α : Type u} [Fintype α] {k : ℕ} {T : Word k α → Prop} [Fintype (Code T)],
    2 ≤ k → ProjectionInjective T → ∀ {m d Q : ℤ},
    2 ≤ m → d ≠ 0 → m ∣ d → m*d^2 ∣ Q →
    IsLeast (Feasible T d Q 4) (Fintype.card (Code T))

/-- In the full-array case the minimum is exactly |α|^k. The base can be composite. -/
def FullThree : Prop :=
  ∀ {α : Type u} [Fintype α] {k : ℕ} {T : Word k α → Prop},
    2 ≤ k → IsFullOA T → ∀ {m : ℤ}, 2 ≤ m → ∀ {b q : ℕ}, 1 ≤ b → 2*b < q →
    IsLeast (Feasible T (m^b) (m^q) 4) (Fintype.card α ^ k)

end OACutChallenge
\end{lstlisting}
The four public signatures from \texttt{Solution.lean} (proof bodies
omitted) are:
\begin{lstlisting}
theorem partial_two : PartialTwo.{u}
theorem full_two : FullTwo.{u}
theorem partial_three : PartialThree.{u}
theorem full_three : FullThree.{u}
\end{lstlisting}
The additional application in \texttt{OLS3Application.lean}
uses the original absolute tolerance \(3/Q\). The word type is
\texttt{Word 2 (Fin 3)} (\texttt{W}) and the support is
\texttt{OLS}. Here are its exact budget definition and theorem signature:
\begin{lstlisting}
def OriginalBudget (d Q : ℤ) (A : Tensor 2 (Fin 3)) : Prop :=
  ∃ (Z B : W → ℤ) (E : W → ℂ),
    (∀ w, (Z w : ℂ) = (d:ℂ) * A w) ∧
    (∀ w, A w = indicator OLS w + (Q:ℂ) * (B w:ℂ) + E w) ∧
    (Q:ℝ)^2 * (∑ w, Complex.normSq (E w)) ≤ 9

theorem minimum_nine (b : ℕ) (hb : 1 ≤ b) :
    (∃ A : Tensor 2 (Fin 3), OriginalBudget ((2:ℤ)^b) ((2:ℤ)^(b+1)) A ∧ CPAtMost A 9) ∧
    ∀ A, OriginalBudget ((2:ℤ)^b) ((2:ℤ)^(b+1)) A → ∀ r, CPAtMost A r → 9 ≤ r
\end{lstlisting}
The complete executable source, including imports and proofs, is available
at the frozen repository commit linked above.

\renewcommand{\refname}{References and primary materials}

\bigskip\section*{Rights notice}
Copyright (c) 2026 An Ju (JA20261201), to the extent of the licensor's rights.
This platform edition is provided under HEX NOAI 1.0. The independently
archived repository-original materials and formal proof code retain their
original MIT + No Capture License (MITNC-1.1) and scope notice. Third-party
material retains its respective licenses. This notice does not assert
ownership of mathematical facts.

\end{document}